\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[hmargin=1.02in,vmargin=0.90in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,microtype}
\usepackage{aimr-frontmatter}
\newcommand{\PaperAssuranceStatus}[1]{%
  \par\noindent\textbf{Assurance status.} #1\par\medskip}
\usepackage[hidelinks,pdfauthor={Robert Barritz},pdftitle={Shortening long chains in P-partition equivalence}]{hyperref}
\ifdefined\pdfgentounicode
  \input{glyphtounicode}\pdfgentounicode=1
\fi
\newtheorem{theorem}{Theorem}[section]
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{remark}
\newtheorem*{example}{Example}
\newcommand{\sh}{\operatorname{sh}}
\newcommand{\inds}{\mathbf{x}}
\PaperTitle{Shortening long chains in $P$-partition equivalence}
\PaperAuthors{Robert Barritz}
\PaperPublicVersion{1}
\PaperEditionDate{11 November 2026}

\begin{document}
\PaperTitleBlock
\begin{abstract}
For naturally labeled posets of Greene shape $(h,2,2,1^4)$, every
nonisomorphic pair with equal $P$-partition generating functions at
height $h\geq666$ admits a simultaneous one-vertex deletion preserving
equality and nonisomorphism. The deletion lowers the first part of the
shape by one. Using a common interval of ideal ranks, the proof expresses
every shortened flag count as an integer linear combination of original
flag counts. Together with ordinal-sum padding, this reduces uniqueness
throughout the family, including height two, to uniqueness at height
$665$, on $673$ vertices.
\end{abstract}
\PaperAssuranceStatus{The shortening theorem and its corollary are
provisional. They have written proofs examined by AI. Exact checks
cover selected cases of rank marking, coefficient transfer, and
vertex recovery. The general
proof still needs mechanical verification or examination by a qualified
human mathematician before the results can be treated as established.
No qualified human mathematical examination is documented.}

\section{Introduction}
For a finite poset $P$ with a natural labeling, put
\[
 K_P(\inds)=\sum_f\prod_{v\in P}x_{f(v)},
\]
where $f$ ranges over weakly order-preserving maps to the positive
integers. A natural labeling increases along strict comparisons, so
$K_P$ depends only on the order. Let $c_i(P)$ be the maximum size of a
union of at most $i$ chains, with $c_0(P)=0$. The positive differences
$c_i(P)-c_{i-1}(P)$ form the Greene shape $\sh(P)$ \cite{Greene}.
The first part is the height, counted in vertices. Write $1^4$ for
four parts equal to one. The shape $(h,2,2,1^4)$ requires $h\geq2$.
Uniqueness at a shape means that $K_P=K_Q$
implies $P\cong Q$ within that shape. A deletion takes the induced
order, and isomorphism concerns the orders.

Liu and Weselcouch show that $K_P$ determines the Greene shape and
leave the family $(h,2,2,1^k)$ open after Theorem~5.5 \cite{LW}.
The height-two classification \cite[Corollary~1.2]{HTwo} establishes
uniqueness for $(2,2,2,1^4)$. The proof below uses its own padding
argument for the full height range. Companion preprints give a collision
at $k=5$ and candidate cutoffs at heights three, four and five
\cite{Seed,HThree,HFour,HFive}. We fix $k=4$ and allow all heights.

\begin{theorem}\label{thm:shorten}
Let $h\geq666$. If $P$ and $Q$ are nonisomorphic naturally labeled
finite posets of Greene shape $(h,2,2,1^4)$ with $K_P=K_Q$, then
there exist elements $x\in P$ and $y\in Q$ such that $P-x$ and $Q-y$
are nonisomorphic, both have Greene shape $(h-1,2,2,1^4)$, and have
equal $P$-partition generating functions.
\end{theorem}

\begin{corollary}\label{cor:finite}
Uniqueness holds for Greene shape $(h,2,2,1^4)$ at every height
$h\geq2$ if and only if it holds at height $665$, on $673$ elements.
\end{corollary}

Browning, Hopkins and Kelley parameterize posets of fixed size minus
height by a longest chain and the attachments of the other vertices.
Their Theorem~1.9 and Proposition~5.11 concern equality of order
polynomials \cite{BHK}. The order polynomial $K_P(1^t)$ combines
the flag counts by the number of nonempty fibers. McNamara and Ward
prove that removing initial jump layers preserves equality of the
full series, and give an equivalence for a single jump-zero element
\cite[Section~5.1, Propositions~5.1 and~5.4 and Corollary~5.3]{MW}.
Here the deletion can be made inside a long chain. It uses the
individual flag counts of the full series.

In each order, the eight vertices outside a longest chain can change
their relation to a chain prefix at only a few indices.
Section~\ref{sec:interval} finds a common interval of ideal ranks
where the feasible outside ideals stay the same. A chain vertex
can then be removed in each order at a corresponding index.
The main step, in Section~\ref{sec:flags}, recovers every new flag
count, including flags that skip the interval endpoints.
Section~\ref{sec:shape} checks shape and restores the removed point
from the shortened order together with the common chain index of deletion.

\section{A common interval of ideal ranks}\label{sec:interval}
First work with one poset of shape $(h,2,2,1^4)$, and fix a longest
chain $v_1<\cdots<v_h$. Its complement $X$ has $m=8$ vertices, and
$n=h+m$. For $x\in X$, let $\ell_x$ be the last index of a chain
vertex below $x$, or $0$ if none exists. Let $u_x$ be the first
index of a chain vertex above $x$, or $h+1$ if none exists. Then
$\ell_x<u_x$. For a prefix of length $i$, put
\[
 A_i=\{x\in X:\ell_x\leq i\},\qquad B_i=\{x\in X:u_x\leq i\}.
\]
An ideal is a chain prefix together with an ideal $S$ of the
induced order on $X$. For a given $i$ this is feasible exactly when
$B_i\subseteq S\subseteq A_i$. The lower bound includes all outside
predecessors of the prefix. The upper bound ensures that the prefix
contains all chain predecessors of $S$. Its rank is $i+|S|$.

Call $i\in\{1,\ldots,h\}$ an event when $A_i$ or $B_i$ changes.
For each event mark the rank edges $j\to j+1$ with
\begin{equation}\label{eq:marked}
 i-1+|B_{i-1}|\ \leq\ j\ \leq\ i+|A_i|-1.
\end{equation}
Also mark the first $|A_0|$ and last $m-|B_h|$ rank edges.
An unmarked run of edges has all its ranks in
\begin{equation}\label{eq:rankband}
 [a+|A_a|,\ b+|B_b|]
\end{equation}
for one prefix interval $[a,b]$ with constant $A_i,B_i$.
Indeed, the event intervals in \eqref{eq:marked} have increasing
endpoints. After an event at $a$, an unmarked run starts at rank
at least $a+|A_a|$. Before the next event at $b+1$, the run ends
at rank at most $b+|B_b|$. The initial and terminal marks give the
same bounds when $a=0$ or $b=h$.

At any rank $j$ in \eqref{eq:rankband}, the feasible outside ideals
are exactly the same set
\[
 \mathcal E=\{S\in J(X):B_a\subseteq S\subseteq A_a\},
\]
where $J(X)$ denotes the set of order ideals of $X$. Each such $S$
determines a unique ideal at rank $j$, with prefix length
$j-|S|\in[a,b]$. Earlier prefixes have rank at
most $a-1+|A_a|$ and later prefixes have rank at least $b+1+|B_b|$.
This explains the marking: an unmarked interval has the same
feasible states at every rank.

At an event $i$, let $e_i$ count thresholds equal to $i$ and let
$g_i$ count vertices $x$ with $\ell_x<i<u_x$. Since $\ell_x<u_x$,
we have $B_{i-1}\subseteq A_i$ and each vertex contributes at most
one threshold at $i$. The difference $A_i\setminus B_{i-1}$ consists
of the vertices with $\ell_x\leq i\leq u_x$. Thus \eqref{eq:marked}
marks $1+|A_i|-|B_{i-1}|=1+e_i+g_i\leq2e_i+g_i$ edges.
Each of the $2m$ thresholds contributes at most twice at an event
or once in the boundary padding, for a total of at most $4m$.

For each $x$ with $\ell_x<i<u_x$ at an event, charge its contribution
to a threshold at $i$ belonging to another vertex $y$. For fixed $x$,
different event indices use different thresholds. Two intervals
$[\ell_x,u_x]$ and $[\ell_y,u_y]$ contribute at most two such charges,
since at most two endpoints lie strictly inside the other interval.
Consequently,
\[
 \sum_i g_i\leq 2\binom{m}{2},\qquad
 \#\{\text{marked edges in one order}\}\leq4m+2\binom{m}{2}=88.
\]

Take the union of the marks from $P$ and $Q$, and mark also the
first and last rank edges. There are at most $178$ marked edges.
There are at most $2m=16$ events per order, since each uses a
threshold. Thus there are at most $32$ event intervals in total,
plus the marks at the two ends. Because the ends are marked, there are at most
$33$ unmarked runs. If all such runs have at most $15$ edges, then
$n\leq178+33\cdot15=673$. For $h\geq666$, we have $n\geq674$ and
can choose a common unmarked interval of ranks $[r,s]$ with
$1\leq r<s\leq n-1$ and $d=s-r\geq16$.

In either order the chain indices $r+1,\ldots,s-m$ are within
$[a+1,b]$ for that order's prefix interval. Their comparisons
to $X$ are constant, since there is no threshold there. The resulting
block of at least eight vertices is a chain whose vertices have
the same comparisons to each point outside the block.
In each order delete the first vertex of this block, at index
$t=r+1$. Write $P'$ and $Q'$ for the two deletions.

\section{Recovering all flag counts}\label{sec:flags}
The coefficient of a monomial with positive exponents
$\kappa_1,\ldots,\kappa_k$ on increasing variable indices counts
flags of ideals at the proper partial sums of the exponents.
Taking unions of the successive fibers of a weak map gives the
bijection \cite[Section~2.5]{LW}. Include ranks $0$ and $n$ as
endpoints in the original order, and $0$ and $n-1$ after deletion.
A chain index counts vertices of the chosen chain. An ideal rank
counts all vertices of the ideal. The chain index of deletion is
$t=r+1$. The original band has rank endpoints $r$ and $s$.

Consider either order and its deletion. Since $t\in[a+1,b]$,
no threshold equals $t$. Thresholds at most $a$ stay fixed and
thresholds beyond $b$ shift down by one, including the upper
sentinel. The shortened prefix interval $[a,b-1]$ therefore
has the same $A$ and $B$ sets. Its band of ranks contains $[r,s-1]$,
so the feasible states there are exactly $\mathcal E$.

Any element above $v_t$ in the original order lies at or above
$v_{t+1}$. For an outside vertex this follows from $\ell_x\geq t+1$.
An original ideal containing $v_t$ has size at least $t$.
A shortened ideal containing an element above $v_t$ contains the
$t-1$ earlier chain vertices and $v_{t+1}$, so it too has size at
least $t$. The ideals of the two orders coincide at ranks below $r$.

At a shortened rank $\rho\geq s$, an ideal contains a later chain
vertex, since otherwise its size is at most $t-1+m<s$. That vertex
forces every predecessor of $v_t$, so adjoining $v_t$ gives an
original ideal at rank $\rho+1$. An original ideal at rank $\rho+1$
also contains a later chain vertex, since otherwise its size is at
most $t+m$. Removing $v_t$ gives the inverse. These maps preserve
outside states and nesting within each exterior range.

\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
Shortened rank $j$ & Original rank & Correspondence \\
\midrule
$j<r$ & $j$ & Same ideal \\
$r\leq j\leq s-1$ & $j$, in the band $[r,s]$ & Same outside state $S$ \\
$j\geq s$ & $j+1$ & Adjoin $v_t$ \\
\bottomrule
\end{tabular}
\end{center}
An interior rank and its state determine the ideal through its
chain prefix. The original band has one additional rank, $s$,
where the same states are available for constructing original flags.

For outside ideals $S,T$, define the matrix $U_j$ by
\[
 U_j(S,T)=\mathbf{1}_{\{S\subseteq T,\ |T|-|S|=j\}},\qquad
 M_D=\sum_{j=0}^{D} U_j .
\]
Here $U_0$ is the identity and $U_j=0$ for $j>m$. At rank distance
$D>0$, two feasible ideals with states $S,T$ are nested exactly
when $M_D(S,T)=1$. The remaining condition after $S\subseteq T$ is
that the chain prefix does not shrink, which means
$|T|-|S|\leq D$. Let $E$ be the diagonal projection onto
$\mathcal E$, and use $\widetilde M_j=EM_jE$ and
$\widetilde U_j=EU_jE$. These projected matrices act on
$V_{\mathcal E}=\mathbb Z^{\mathcal E}$, identified with the
coordinate submodule of $\mathbb Z^{J(X)}$ supported on $\mathcal E$.
The restriction of $E$ to $V_{\mathcal E}$ is its identity.
We display the projections when multiplying by matrices on the
full outside-state space.

Fix the exterior cuts of a flag of the shortened order. Let
$\rho_-<r$ and $\rho_+>s-1$ be the closest exterior ranks, using
the endpoints when needed. Sum all exterior flags to obtain a row
of weights at $\rho_-$ and a column at $\rho_+$,
indexed by their outside states. Under the bijections these weights
are the same in the original order, where the right cuts shift up by
one. If there are no interior cuts, the linking gap is at least
$m$ before and after deletion and has matrix $M_m$ in both.

When there is an interior cut, put $\alpha=r-\rho_-$ and
$\beta=\rho_+-(s-1)$. The corresponding exterior distances in the
original order are the same. Describe the interior cuts by offsets
$p,q\geq0$ from the two ends and a list $\gamma$ of positive gaps
between successive cuts. Between the exterior weights the flag count
uses the matrix
\begin{equation}\label{eq:product}
 L(p)\widetilde M_{\gamma_1}\cdots\widetilde M_{\gamma_k}R(q),
 \qquad L(p)=M_{\alpha+p}E,\quad R(q)=EM_{\beta+q}.
\end{equation}
The span $p+\sum_i\gamma_i+q$ is $d-1$ in the shortened order
and $d$ in the original order. For a span-$d$ product the first cut
is $r+p$, the intervening gaps are $\gamma$, and the last cut is
$s-q$. The right exterior cut is $\rho_++1$.
The nesting rule uses just the chain-prefix length and the outside
ideal. The next lemma applies to any choice of the interior states.

\begin{lemma}\label{lem:transfer}
Let $m\geq1$ and $d\geq2m$. For each pattern $(p,\gamma,q)$ of span
$d-1$, there is an integer linear combination of products
\eqref{eq:product} of span $d$ equal to its product. The coefficients
and patterns depend only on $m,d,p,\gamma,q$. The identity holds for
every $m$-element poset $X$, every $\mathcal E\subseteq J(X)$, and all
positive integers $\alpha,\beta$.
\end{lemma}

\begin{proof}
\emph{Expand by cardinality.}
Take the endpoint differences
\[
\begin{aligned}
 L_0&=L(0), & L_i&=L(i)-L(i-1)=U_{\alpha+i}E \quad (i>0),\\
 R_0&=R(0), & R_j&=R(j)-R(j-1)=EU_{\beta+j} \quad (j>0).
\end{aligned}
\]
Expand \eqref{eq:product} by telescoping at the ends and expanding the
interior factors in $\widetilde U_j$. Since $\widetilde U_0=E$
is the identity on the interior states, the resulting words have
the form
\begin{equation}\label{eq:word}
 L_i\,\widetilde U_{\eta_1}\cdots\widetilde U_{\eta_\nu}\,R_j,
 \qquad \eta_\ell>0.
\end{equation}
Every factor is nondecreasing in outside cardinality. A word
raises cardinality by at least $w=i+\sum_\ell\eta_\ell+j$, so it
vanishes if $w>m$.

\emph{Restore the span with a saturated factor.}
First consider a word of weight $w\leq m$ with a saturated factor
$S_*= \widetilde M_m$ inserted immediately before $R_j$.
This factor can absorb extra span, since $\widetilde M_D=S_*$ for
every $D\geq m$. Expand the end differences and
$\widetilde U_k=\widetilde M_k-\widetilde M_{k-1}$. A factor
$\widetilde M_0=E$ consumes no gap and can be omitted.
Each resulting term has span at most $w$ apart from the inserted
factor. Give that factor all the remaining span up to $d$.
The assigned gap is at least $d-w\geq m$, so it has matrix
$S_*$. The result is a signed sum of span-$d$ products.

\emph{Insert the factor using its inverse.}
To recover the word without an inserted factor, write
$S_*=E+N$, where $N=\sum_{j=1}^{m}\widetilde U_j$.
As $N$ strictly raises cardinality, $N^{m+1}=0$. Within the
interior states the inverse of $S_*$ is
$E-N+\cdots+(-1)^mN^m$. Insert this inverse followed by $S_*$
before $R_j$ in \eqref{eq:word}. Their product is $E$, so the word
is unchanged. Expanding the inverse gives words with a saturated
factor of the preceding kind. Words of weight
greater than $m$ vanish even with the saturated factor, which
cannot decrease cardinality. The remaining words have the required
span-$d$ expansions.

\emph{Read the common rank patterns.}
The difference choices, their signs, and the cutoff $w\leq m$ use
only the pattern and the integers $m,d$. For each retained term
the assigned gap is fixed by those choices and $d$. Thus the same
original patterns and integer coefficients work for every allowed
state set and every pair of exterior distances.
\end{proof}

\begin{example}[A complete flag count]
Take a chain $v_1<\cdots<v_{11}$ and outside vertices $x,y,z$,
with additional generating comparisons $v_1<x$, $y<v_{11}$,
$v_1<z<v_{11}$, and $y<x$. The original rank band is $[4,10]$.
Delete $v_5$ to obtain the band $[4,9]$. The shortened flag at
proper ranks $(3,5,6,8,10)$ skips both band endpoints.

Its interior cuts are $(5,6,8)$, so the product in
\eqref{eq:product} is $L(1)\widetilde M_1\widetilde M_2R(1)$ with
$\alpha=\beta=1$. Increasing its last interior gap from two to three
gives the original interior cuts $(5,6,9)$ and adds
$L(1)\widetilde M_1\widetilde U_3R(1)$. With $m=3$, the factor
$\widetilde U_3$ uses the entire possible cardinality increase.
Thus the added term equals
$L(0)(\widetilde M_3-\widetilde M_2)\widetilde M_3R(0)$.
The last factor $\widetilde M_3$ is saturated. It can occupy a gap of three or four,
giving span six to both products. Write $f_R(T)$ for the number
of ideal flags of $R$ at proper ranks $T$. Including the exterior
cuts gives
\[
\begin{aligned}
 f_{P'}(3,5,6,8,10)
   ={}& f_P(3,4,6,10,11)-f_P(3,4,7,10,11)\\
      &{}+f_P(3,5,6,9,11)\\
   ={}& 101-102+111=110 .
\end{aligned}
\]
Both ideal flags and linear extensions give these four counts in
the supplied replay.
\end{example}

For either order, multiply each product by its own exterior
weights to recover a full flag count. The same signed combination
of original rank sets works for $P$ and $Q$ even when their
outside orders, feasible states, and exterior weights differ.
Since $K_P=K_Q$ gives equality at each queried original rank set,
we have $K_{P'}=K_{Q'}$. This transfer uses the rank band and
exterior correspondence. The structural hypotheses needed for shape
and recovery enter in the next section.

\section{Shape, nonisomorphism and the height bound}\label{sec:shape}
The complement of the chosen longest chain has height at most two.
Any chain of three outside vertices, combined with the chosen
chain, would contradict $c_2=h+2$. In either order a chain avoiding
the whole chosen block has at most $h-8+2$ vertices. The shortened
chosen chain has length $h-1$, so every longest chain after deletion
meets the surviving block. Any chain meeting the block can include
all of its surviving vertices because they have identical exterior
comparisons. It can also be extended by reinserting the deleted
vertex. Thus the height after deletion is $h-1$, and every longest
chain contains the surviving block.

For $i\geq2$, an optimal union of $i$ chains in the shortened order
has size at least $c_i(P)-1\geq h+1$ in the case of $P'$.
The union can omit at most $(h+7)-(h+1)=6$ points. The block has
at least seven survivors, so the union meets it. The removed vertex can be
inserted into a constituent chain that meets the block. It follows
that $c_i(P')=c_i(P)-1$, and the same reasoning applies to $Q'$.
Only the first part of the shape changes.

\subsection*{Recovering the deleted vertex}
The successor $v_{t+1}$ of the deleted vertex belongs to every
longest chain of the shortened order. Its position on any such
chain is one plus the maximum length of a chain strictly below it.
Otherwise a longer prefix below it would extend a longest chain.
This position is the same index $t=r+1$ in both orders, as seen
on their shortened chosen chains. A vertex in that position on
every longest chain is unique. An isomorphism between $P'$ and $Q'$
therefore matches their specified successors. In each order,
$v_t<v_{t+1}$, and the two vertices have the same comparisons
with every other vertex. This holds along the chosen chain and
for every outside vertex by the choice of the block. Replacing
the successor by a two-element chain with those comparisons
recovers the original order. Thus an isomorphism of the deletions
would extend to the original orders, completing the proof of
Theorem~\ref{thm:shorten}.

\begin{proof}[Proof of Corollary~\ref{cor:finite}]
A collision above height $665$ shortens to one at height $665$
by Theorem~\ref{thm:shorten}. For a collision at $2\leq h<665$,
repeatedly adjoin a common least vertex. If a weak map sends the
new vertex to $a$, its restriction to $P$ takes values at least $a$.
Summing over $a$ sends $K_P$ to
\[
 \sum_{a\geq1} x_a K_P(x_a,x_{a+1},\ldots),
\]
so equality persists. A maximum union of $i\geq1$ chains gains
exactly one element. The new least vertex can join a maximizing
union, and removing it leaves a union of at most $i$ original
chains. Thus only the first Greene part increases, also when
$h=2$. Removing the unique least vertex recovers the original
order, so nonisomorphism persists. Uniqueness at height $665$
therefore implies uniqueness at every height $h\geq2$. The reverse
implication follows by taking $h=665$.
\end{proof}

\clearpage
\section{Scope, further extensions, and assurance}
\subsection{Scope and further directions}
The reduction concerns the fixed tail $(2,2,1^4)$. The bound $665$
is sufficient, and uniqueness at that height remains open.
The count of rank marks and the transfer lemma use the size $m$
of the outside order. Here $m=8$ also gives the block size used in
the shape and recovery arguments.

At height $665$ one can describe each order by a longest chain,
an outside order on eight points and the threshold pairs
$(\ell_x,u_x)$. A direct scan would start with $\binom{667}{2}^8$
nominal threshold assignments per labeled outside order, before
enforcing consistency, longestness and shape. A practical search
would need to reduce these attachment templates up to isomorphism
and compare compressed flag information. The supplied replay tests
the shortening mechanism on specified inputs.

\subsection{Research standard, status and verification}
This paper uses the author's AI Assisted Mathematical Research
Public Release Standard (AIM-R), version 2.6, editorial edition 2
\cite{AIMR}. Theorem~\ref{thm:shorten} and Corollary~\ref{cor:finite}
are candidate results. Their evidence is the written proof,
internal and external AI examinations, and exact finite checks of
rank marking, coefficient transfer, Greene shape and recovery. The
universal proof has no mechanical verification. The claim map
and verification report distinguish the proof from the finite tests.

\subsection{AI assistance and actual human assessment}
Codex developed and checked the argument, wrote the original finite
controls and prepared the manuscript. Fresh Codex contexts examined
the statements and proof. Claude Opus 5.5 (Anthropic) provided
adversarial review of Revision~1. ChatGPT (OpenAI) did so for the
10 November candidate and the DOI-linked edition before this revision.
Robert Barritz directs the investigation and is responsible for
release and corrections. No qualified human mathematical examination
is documented.

\subsection{Tools and computational resources}
The finite controls use exact integer arithmetic in Python and
run on an ordinary computer using the standard library. The written
proof uses no computational premise.

\subsection{Reproducibility and supporting material}
The paper and \nolinkurl{P_partition_chain_shortening_V1_support.zip}
share the Version~1 record \href{https://doi.org/10.5281/zenodo.24139450}{doi:10.5281/zenodo.24139450}.
The archive contains the sources, the claim map, the assurance record and the
Verification and Reproducibility Report at
\begin{center}
 \nolinkurl{report/Verification_and_reproducibility_report_V1.pdf}.
\end{center}
The README gives the integrity and finite replay commands and
points to the Control Sheet.

\subsection{Reuse and declarations}
Original material is offered under CC0 1.0 Universal. Cited works
retain their applicable rights.

\subsection{Corrections}
Reports may be submitted at \url{https://tally.so/r/XxVr7O},
identifying the edition and statement. Released editions will be
preserved and substantive corrections linked to the affected version.

\end{document}